\documentclass[11pt]{article}
\usepackage[margin=0.75in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact finite-boost ambiguity of compact affine Mellin sources in a leading reflected graviton interface},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title{Exact finite-boost ambiguity of compact affine Mellin sources in a leading reflected graviton interface}
\author{Lin Tao\\Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Finite relative-boost records need not identify a leading reflected spectral band of a nonnegative compact affine source. We prove exact calibrated aliases for arbitrary finite unfiltered reflected and directional observations, even with both true variances and the affine squared norm fixed. For each fixed budget and bounded tag interval the target separation is uniform over all placements, including zero, the support-width seam, long tags, and arbitrary coalescence. A single pre-menu marker source, parity-normalized jets, differentiated Cauchy jumps and exact autocorrelation support guards enable a compact family of supported quadratic contractions. Unrestricted finite menus and a stipulated Gaussian aperture also retain pointwise alias results. All statements concern variable calibrated source profiles, not fixed-source gravitational state extensions.
\end{abstract}
\section{Leading physical-source interface}
Relative boosts can resolve intermediate area in null-cone quantization. Chandrasekaran~\cite{ch}, Eqs.~(4.28a), (E.4)--(E.8), derives the leading affine-frequency wavepacket and reflected Mellin amplitude. We freeze that leading formula, without the further narrow-smearing approximation (E.9), and allow the true affine source profile to vary under stringent calibrations. The question is an inverse problem for these source profiles, not the interacting pure-extension question of Sec.~7.1 in \cite{ch}.

Fix $0<u_-<u_+<\infty$, $\omega_1,c_\perp,s_b>0$. Let $p=p_R\ge0$ be real and smooth with compact support in $[u_-,u_+]$, reflected by $p_L(-u)=p_R(u)$. Define the log coordinate, affine profile and transform by
\[
 x=\log(\omega_1u),\quad h(x)=p(e^x/\omega_1),\quad
 H(\nu)=\int_{\mathbb R}h(x)e^{i\nu x}\,dx .
\]
The support of $h$ is in the fixed compact interval $I=[a,b]=[\log(\omega_1u_-),\log(\omega_1u_+)]$, of length $\ell=b-a>0$.

For completeness the leading right wavepacket is
$\psi_R(\omega)=\sqrt{c_\perp\omega}\int p(u)e^{i\omega u}du$ for $\omega>0$. The Mellin transform with kernel
$\omega^{-1/2}(\omega/\omega_1)^{-i\nu}/\sqrt{2\pi}$ cancels the square-root frequency. Damp the integral by $e^{-\tau\omega}$, $\tau>0$. For fixed real $\nu$,
\[
 \int_0^\infty\omega^{-i\nu}e^{-(\tau-iu)\omega}d\omega
 =\Gamma(1-i\nu)(\tau-iu)^{-1+i\nu}.
\]
As $\tau\to0$, $(-iu)^{-1+i\nu}=i e^{\pi\nu/2}u^{-1+i\nu}$, and the reflected phase gives $-i e^{-\pi\nu/2}u^{-1+i\nu}$. These limits are justified on the compact positive support; the original Fourier transform of the smooth compact source decays rapidly at large $\omega$, and the Mellin integrand is integrable at zero. We recover exactly the leading amplitudes (E.7) of \cite{ch},
\begin{equation}\label{mellin}
 m_R=i\sqrt{\frac{c_\perp}{2\pi}}e^{\pi\nu/2}\Gamma(1-i\nu)H(\nu),
 \qquad m_L=-e^{-\pi\nu}m_R .
\end{equation}
The boost acts by multiplication by $e^{i\eta\nu}$; the leading area-change relation is $s'-s_b=2\pi\nu$. Thus using $|\Gamma(1-i\nu)|^2=\pi\nu/\sinh(\pi\nu)$,
\[
 -\overline{m_L}m_R=W_0(\nu)|H(\nu)|^2,\quad
 W_0(\nu)=\frac{c_\perp}{2\pi}\frac{\pi\nu}{\sinh(\pi\nu)}>0
\]
with the continuous value at zero. The uncut cross-spectral weight is negative, so the zero-boost reflected record is negative.

We consider this uncut leading record (model A), and also a stipulated known aperture (model B). In B put
\[
 A(\nu)=e^{-\pi^2\nu^2/\sigma_s^2}\,C(\nu),\quad
 C=1\quad\text{or}\quad C=1_{\nu\ge-L_c},\quad L_c=\frac{s_b}{2\pi}.
\]
The Gaussian parameter $\sigma_s>0$ is fixed; the factor is the single additional square-root endpoint weight in the leading E.7 discussion of \cite{ch}, with initial area frozen at the centre. The optional positive-final-area cut is imposed here as a known spectral filter, not a proved exact representation of the interacting clock or area-projected experiment. Model A has $A=1$. For real $h$, $|H|^2$ is even, giving a common even weight
\begin{equation}\label{weight}
 W(\nu)=W_0(\nu)[A(\nu)+A(-\nu)]/2>0\quad\text{a.e.}
\end{equation}
The sign-reversed real reflected record and positive band target are
\begin{equation}\label{record}
 F_\eta=\int_{\mathbb R}W|H|^2\cos(\eta\nu)d\nu,\qquad
 T=\int_{J}W_0 A |H|^2d\nu,
\end{equation}
where $J=[\nu_1,\nu_2]$ with $0<\nu_1<\nu_2<\infty$; the physical real cross record is $-F_\eta$ (the full cross record is real in A; only its real part is used in B). The target is a positive-frequency contribution to the leading reflected area-change band, not the complete directional probability. A symmetric two-sided band target works identically.

In either model we allow finitely many real and imaginary parts of
\begin{equation}\label{dir}
 D_{\pm,\eta}=\int_{\mathbb R}W_0 A e^{\pm\pi\nu}|H|^2 e^{i\eta\nu}d\nu .
\end{equation}
These are exactly the leading directional characteristic integrals of $m_R,m_L$ after applying the known common aperture $\sqrt A$ to the two amplitudes. In A the aperture is absent ($A=1$); the directional multipliers do not decay exponentially and require a separate argument. In B the additional Gaussian permits the simpler analytic-gradient argument. Known nonzero overall phase factors are immaterial.

In model A we also fix the actual unfiltered directional wavepacket norms (the leading raw one-graviton variances):
\begin{equation}\label{raw}
 V_R=\int |m_R|^2d\nu,\qquad V_L=\int |m_L|^2d\nu,\qquad
 V:=V_R=V_L=\frac{c_\perp}{2}\int_{\mathbb R}\nu\coth(\pi\nu)|H(\nu)|^2d\nu .
\end{equation}
Indeed their weights are $W_0e^{\pm\pi\nu}$, and since $|H|^2$ is even, both evenize to $W_0\cosh(\pi\nu)$. The multiplier has linear growth and a finite continuous value at zero; $H$ is Schwartz. By the Mellin transform in \eqref{mellin}, with $w=\log(\omega/\omega_1)$, the map $\psi\mapsto\sqrt{\omega}\psi(\omega)$ is an isometry from $L^2(d\omega)$ to $L^2(dw)$, followed by a unitary Fourier transform. Thus these are the actual raw leading norms entering the denominator in (E.6) of \cite{ch}, not an affine $L^2$ proxy or an aperture-filtered norm. The idealized uncut model includes all $\nu$, as in (E.8). For normalized observations we fix any needed denominators as additional exact observations (in A the raw norm $V$ and, if needed, $F_0$; in B the appropriate filtered zero-tag values).
\section{Exact unknown-source calibration theorem}
Fix finitely many distinct nonnegative integers $j\in\mathcal J$, including zero. The affine moments and optional exact affine squared norm are
\begin{align*}
 M_j(h)&=\int u^jp(u)du=\omega_1^{-j-1}\int e^{(j+1)x}h(x)dx,\\
 Q(h)&=\int p(u)^2du=\omega_1^{-1}\int e^xh(x)^2dx .
\end{align*}
Call a baseline admissible for the plateau argument if $h_0$ is positive on $I^\circ$, vanishes smoothly outside $I$, has two interior open plateaus of unequal positive heights $A_1,A_2$, and is normalized to $M_0=1$. Such functions exist. All calibration values below are actual baseline values, not arbitrary constraints that may be inconsistent.

\begin{theorem}\label{main}
There exists a single plateau baseline $h_0$, fixed independently of all finite menus (including the moment indices), with the following property. For every finite list of legal reflected and directional observations \eqref{record}--\eqref{dir} in model A, there are admissible sources arbitrarily close to $h_0$ in any fixed finite $C^k$ norm with exactly the same $M_j,Q$, both true raw variances \eqref{raw}, and all the observed values, but with different $T$. They retain the same compact support, nonnegativity and reflected relation. In model B the same conclusion holds with aperture-filtered observations and affine calibrations, without imposing the additional raw variance calibration. In fact any plateau baseline suffices in B, and also in A if only reflected records and raw zero-tag variances are used. In each stated case the obstruction holds for every deterministic adaptive procedure terminating after finitely many legal queries on that baseline.
\end{theorem}
Theorem~\ref{main} is pointwise in the menu. The following stronger uniform result concerns fixed-budget bounded tags in model A.

\begin{theorem}[Uniform finite-budget ambiguity]\label{uniform}
For the same fixed marker baseline $h_0$ of Theorem~\ref{main}, fix $m\ge1$, a finite $k\ge0$, $r>0$, and a finite $M\ge\ell$. Put $K_{\rm tag}=[0,M]$. In model A include $F_0$ as an additional calibration. There exists $c>0$, depending only on the frozen baseline, calibrations and band $J$, and on $m,k,r,K_{\rm tag}$, with the following property. For every list of at most $m$ absolute tags from $K_{\rm tag}$, including repeats, there is a real smooth admissible $h$ with
\[
 \|h-h_0\|_{C^k}<r,\quad T(h)-T(h_0)=c,
\]
the same support and reflection relation, the same $M_j,Q,V_R,V_L,F_0$, and the same $F_\eta,R_\eta,I_\eta$ at every listed tag (where $R_\eta,I_\eta$ are the real and imaginary unfiltered directional rows). In particular, every deterministic adaptive strategy terminating on $h_0$ within this budget and tag interval has worst-case exact-data target error at least $c/2$ on this calibrated class; the same $c$ works irrespective of collisions, including at zero and on either side of the support width. The assertion also holds for closeness measured in the original affine coordinate and normalized readings using preserved positive denominators.
\end{theorem}
Here $m,k$ are integers. No rate for $c$ as $m$ or $M$ grows, or uniformity for an unbounded tag interval, is asserted. Both theorems follow by exact supported quadratic inversion after checking true gradient rank; for Theorem~\ref{uniform} the full confluent normalization and compact cover are essential.

\section{Observation gradients and analytic boundary tools}

Write $F_b=\int_{\mathbb R} W b |H|^2$ for real even multipliers $b$. In model A the reflected observation multipliers are cosines; the directional multipliers are handled separately. In B, on $\nu>0$, put $\chi=1_{\nu\le L_c}$ for the clipped case and $\chi=1$ otherwise. The evenized complex directional multiplier before taking real and imaginary parts is
\[
 \frac{e^{\pm\pi\nu+i\eta\nu}+\chi e^{\mp\pi\nu-i\eta\nu}}{1+\chi}.
\]
This follows by splitting the integral into $\pm\nu$ and using real $h$. Each resulting observation multiplier is real analytic on positive intervals away from $L_c$ (all positive frequencies if uncut). Take a real basis $b_1,\ldots,b_m$ of their finite span modulo almost-everywhere equality, including cosines and necessary filtered denominators; in A take just the reflected cosines (deduplicated by absolute tag, including zero if needed). This automatically handles repeated or opposite boosts and redundant directional readings.

The target multiplier on the positive half-line is
\begin{equation}\label{targetmult}
 b_J=1_J\frac{W_0 A}{2W},
\end{equation}
extended evenly. It has a nonzero jump at a band endpoint distinct from the possible clipping boundary, since there are two endpoints and at most one clip. For an uncut model there is no clipping boundary. A finite linear combination of observation multipliers is analytic near that endpoint, and cannot agree almost everywhere with $b_J$ on the adjacent open intervals. Thus $b_J$ is outside the span. For a symmetric band simply use $1_{\{|\nu|\in J\}}$ and the same argument. In A, $b_J=1_{\{|\nu|\in J\}}/2$.

For every such multiplier the genuine real differential at $h_0$ in a real smooth direction $v$ is
\begin{equation}\label{grad}
 DF_b(h_0)[v]=\int v(x)g_b(x)dx,\qquad
 g_b(x)=2\int_{\mathbb R} Wb\overline{H_0}e^{i\nu x}d\nu .
\end{equation}
The factor two follows from exact quadratic expansion. These expressions are real by conjugate symmetry. In model A the thermal factor supplies exponential integrability in $|\nu|$ on each strip $|\operatorname{Im} x|<a\prime<\pi$; in B the Gaussian dominates the directional growth at most $e^{\pi|\nu|}$. Thus $g_b$ is analytic on a connected strip containing the real axis, entire in B. Differentiation and analytic continuation follow by domination on compact substrips. Jumps in frequency of the band or clipping indicator are harmless here.

In model A the reality of $h$ implies $D_{-,\eta}=\overline{D_{+,\eta}}$ and $D_{+,-\eta}=\overline{D_{+,\eta}}$. Thus, in addition to $V$, use distinct positive absolute tags $\eta$ and write $R_\eta=\operatorname{Re}D_{+,\eta}$, $I_\eta=\operatorname{Im}D_{+,\eta}$. Splitting the weights into even and odd parts yields
\begin{align}
 R_\eta&=\frac{c_\perp}{2}\int\nu\coth(\pi\nu)|H|^2\cos(\eta\nu)d\nu,\label{real}\\
 I_\eta&=\frac{c_\perp}{2}\int\nu |H|^2\sin(\eta\nu)d\nu.\label{imag}
\end{align}
Unrequested quadratures can harmlessly be adjoined. For the smooth autocorrelation $A_h(\eta)=\int h(x)h(x+\eta)dx=(2\pi)^{-1}\int |H|^2\cos(\eta\nu)d\nu$, we have $I_\eta=-\pi c_\perp A_h'(\eta)$. The autocorrelation is supported in $[-\ell,\ell]$. Therefore $I_\eta$ is identically zero on the whole admissible class for $|\eta|\ge\ell$, including the equality case by smoothness. These and the conjugacy relations are true redundancies. Rank of the full imaginary Hermite family at the width is therefore impossible. A near-width imaginary row below the width, however, need not be zero.

\begin{lemma}[Exact support guard]\label{guard}
Let $v$ be a real smooth perturbation supported in a compact $K\subset I^\circ$, with $\delta=\operatorname{dist}(K,\{a,b\})>0$. Then $I_\eta(h_0+v)=I_\eta(h_0)$ for $|\eta|>\ell-\delta$.
\end{lemma}
\begin{proof}
The autocorrelation difference is
\[
 A_{h_0+v}(\eta)-A_{h_0}(\eta)=\int[h_0(x)v(x+\eta)+v(x)h_0(x+\eta)+v(x)v(x+\eta)]dx.
\]
In every term at least one argument lies in $K\subset[a+\delta,b-\delta]$ and the other in $I$. Thus their distance is at most $\ell-\delta$. The difference and all derivatives, being smooth, vanish outside that smaller interval. The assertion follows from $I_\eta=-\pi c_\perp A_h'(\eta)$. This controls the actual nonlinear difference, not the baseline value alone or merely a tangent approximation.
\end{proof}

In the inverse Fourier convention $(2\pi)^{-1}\int H(\nu)e^{-i\nu x}d\nu$, let $\mathcal L=|D|$ have multiplier $|\nu|$. Decompose
\[
 \nu\coth(\pi\nu)=|\nu|+r(\nu),\qquad
 r(\nu)=\frac{2|\nu|}{e^{2\pi|\nu|}-1},\quad r(0)=1/\pi.
\]
Exact real differentiation of the quadratic data at $h_0$ gives the following gradients (pair each with the real variation $v$ by integration in $x$):
\begin{align}
 \nabla R_\eta(x)&=\pi c_\perp[\mathcal L h_0(x+\eta)+\mathcal L h_0(x-\eta)]+g_\eta(x),\label{rawR}\\
 \nabla I_\eta(x)&=\pi c_\perp[h_0'(x-\eta)-h_0'(x+\eta)],\label{rawI}\\
 \nabla V(x)&=2\pi c_\perp\mathcal L h_0(x)+g_0(x),\label{rawgradient}\\
 g_\eta(x)&=c_\perp\int r(\nu)\cos(\eta\nu)\overline{H_0(\nu)}e^{i\nu x}d\nu.\notag
\end{align}
Indeed $2\operatorname{Re}(\delta H\overline{H_0})$ is the differential of $|H|^2$. The identity $\int\nu\overline{H_0(\nu)}e^{i\nu x}d\nu=-2\pi i h_0'(x)$ fixes the sign in \eqref{rawI}; the real shifted terms follow from the cosine decomposition. Each $g_\eta$ is holomorphic on $|\operatorname{Im}x|<a'<2\pi$ by exponential decay of $r$. Full gradients, however, include the unsmoothed translated nonlocal and ordinary derivatives.

For any fixed finite derivative order in $\eta$, differentiating under the integrals is justified by Schwartz decay and polynomial growth of the true weights. Thermal and reflected/band analytic gradients retain their exponential strip bounds on compact substrips. In particular, at a nonzero tag the differentiated unsmoothed parts are exactly
\begin{align}
 \partial_\eta^j\nabla R_\eta
 &=\pi c_\perp[(\mathcal L h_0)^{(j)}(x+\eta)+(-1)^j(\mathcal L h_0)^{(j)}(x-\eta)]+\partial_\eta^j g_\eta(x),\label{jetR}\\
 \partial_\eta^j\nabla I_\eta
 &=\pi c_\perp[(-1)^j h_0^{(j+1)}(x-\eta)-h_0^{(j+1)}(x+\eta)].\label{jetI}
\end{align}
These are tag derivatives of the actual nonlinear records' gradients; their signs will allow all coalescing orders to be separated together.

\paragraph{Smooth parity-normalized tags at zero.}
At zero raw tag jets are redundant: $F,R$ are even, $I$ is odd, $R_0=V$, and $I_0=0$ identically. Put $s=\eta^2$, $S=M^2$, and
\[
 G_F(s)=F_{\sqrt s},\quad G_R(s)=R_{\sqrt s},\quad
 G_I(s)=I_{\sqrt s}/\sqrt s\quad(s>0).
\]
Set $G_I(0)=I'_0$ by continuity. Equality of this extra zero-seam functional is a stronger constraint in our construction, not an extra measured observable. The ordinary imaginary record is restored exactly by multiplication by $\eta$ and the odd sign symmetry.

No analyticity in tag is assumed. For even smooth $g$, the lift of $d/ds$ under $s=\eta^2$ is
\[
 Dg(\eta)=\frac{g'(\eta)}{2\eta}=\frac12\int_0^1 g''(t\eta)dt.
\]
It extends even smoothly through zero; iteration and differentiation under this integral bound $D^jg$ by $2^{-j}\sup|g^{(2j)}|$ on the symmetric tag interval. For odd $g$, first use the even function $g(\eta)/\eta=\int_0^1g'(t\eta)dt$. The resulting continuous derivatives are the actual right derivatives in $s$ at zero (integrate the next continuous derivative from a positive point and pass to zero). Taylor's formula gives
\[
 \left.\partial_s^j g(\sqrt s)\right|_{0}=\frac{j!}{(2j)!}g^{(2j)}(0),\qquad
 \left.\partial_s^j\frac{g(\sqrt s)}{\sqrt s}\right|_{0}=\frac{j!}{(2j+1)!}g^{(2j+1)}(0)
\]
for even and odd $g$, respectively. The kernels have corresponding bounds $C_j|\nu|^{2j}$ and $C_j|\nu|^{2j+1}$, alongside the actual at-most-linear weights. These bounds and Schwartz decay justify all finite derivatives and continuous bilinear coefficients in the closed squared-tag interval, on every fixed finite compact-source variation chart.

At a fixed positive center, the jet transformation from ordinary $\eta$ is triangular, with nonzero leading factors $(2\eta)^{-j}$ for $F,R$ and $\eta^{-1}(2\eta)^{-j}$ for normalized $I$. No bound on its inverse as $\eta\downarrow0$ is used. At zero the true gradient jets from \eqref{jetR}--\eqref{jetI} are instead
\begin{align}
 \partial_s^j\nabla G_R(0)&=2\pi c_\perp\frac{j!}{(2j)!}(\mathcal L h_0)^{(2j)}+\text{analytic remainder},\label{zeroR}\\
 \partial_s^j\nabla G_I(0)&=-2\pi c_\perp\frac{j!}{(2j+1)!}h_0^{(2j+2)},\label{zeroI}
\end{align}
and $\partial_s^jG_F(0)$ has spectral multiplier $(-1)^j j!\nu^{2j}/(2j)!$ in \eqref{grad}. The even ordinary derivative orders in \eqref{zeroI}, starting with two, are essential.

\newpage
\begin{lemma}[Local analytic boundary regularity]\label{robin}
For real $f\in C_c^\infty(\mathbb R)$ on an open interval:
\begin{enumerate}
\item If $f$ is real analytic there, so is $\mathcal L f$.
\item If a finite sum $\sum_{j=0}^{p}[c_j(\mathcal L f)^{(j)}+d_j f^{(j+1)}]$ is real analytic there for real constants $c_j,d_j$ not all zero, then $f$ is real analytic there.
\item If
\[
 \sum_j a_j(\mathcal L f)^{(2j)}+\sum_j b_j f^{(2j+2)}+A(x)f=B(x)
\]
there, with finite real coefficients and real analytic $A,B$, then $f$ is locally analytic wherever at least one derivative coefficient is nonzero, or where $A$ is nonvanishing. This includes $\mathcal L f=A_*f+B_*$. 
\end{enumerate}
\end{lemma}
\begin{proof}
The Poisson extension is the real part of the holomorphic signal
\[
 Z(z)=\pi^{-1}\int_{-\infty}^0 H_f(\nu)e^{-i\nu z}d\nu,\qquad \operatorname{Im}z>0 .
\]
The factor $e^{\nu\operatorname{Im}z}$ decays in the half-plane and Schwartz decay gives all derivatives continuous to the boundary. Fourier inversion and reality give $\operatorname{Re}Z=f$, $\operatorname{Re}Z'=f'$, and $\operatorname{Im}Z'=\mathcal L f$; the inward normal derivative of the real Poisson extension is $-\mathcal L f$.

For (1), locally subtract the holomorphic extension of the real analytic $f$ from $Z$; its boundary values are purely imaginary. Schwarz reflection (after multiplication by $i$) extends the difference and hence $Z$. In particular the imaginary part of $Z'$ is real analytic. For (2)--(3), the displayed relation (without $Af$ in (2)) has left side $\operatorname{Im}[P(\partial)Z+iAZ]$, with $A=0$ for (2) and, respectively,
\[
 P(X)=\sum_j(c_j+i d_j)X^{j+1},\qquad
 P(X)=\sum_j a_jX^{2j+1}+i\sum_j b_jX^{2j+2}.
\]
In the first case real and imaginary coefficients cannot cancel; in the second case their orders also differ. If a derivative coefficient is present, $P$ has nonzero constant leading coefficient. Extend analytic $A$ and the right side $B$ holomorphically to a small disk. Then $P(\partial)Z+iAZ-iB$ has real boundary and extends by reflection. Hence $P(\partial)Z+iAZ=G$ with holomorphic $G$ on the disk. The linear system for derivatives through order $\deg P-1$ has analytic coefficients and forcing. Its solution with initial data at an upper-half point extends across the diameter: on a smaller convex disk, successive integration of bounded holomorphic coefficients and forcing converges by factorial bounds for iterated integrals. Uniqueness identifies it with $Z$ on the upper portion, so its real trace is analytic. If in (3) $P=0$, direct division gives analyticity where $A\ne0$.
\end{proof}

\section{A single pre-menu nonanalytic baseline}
We now build the stronger baseline used for arbitrary finite unfiltered tags. First take a positive-interior smooth base $f$ on $I$, zero outside, flat at $a,b$, analytic except at a finite set $S_{\rm base}$ containing $a,b$, with two unequal positive constant open plateaus. One explicit construction uses rescaled copies of the step
\[
 \theta(s)=\begin{cases}
 0,&s\le0,\\
 \displaystyle\frac{e^{-1/s}}{e^{-1/s}+e^{-1/(1-s)}},&0<s<1,\\
 1,&s\ge1.
 \end{cases}
\]
Use endpoint factors $\theta((x-a)/d)$ and $\theta((b-x)/d)$ with sufficiently small $d>0$, multiplied by a positive interpolation between two constants using a third rescaled step in the middle. This is analytic on each open piece, with finite transition breakpoints; two positive constant subintervals remain away from the endpoints.

Choose disjoint small placement intervals accumulating only at $a$ and at $b$, respectively, avoiding base breakpoints and both plateaus. Within each choose endpoints $l_n<r_n$ successively by the following finite induction. Starting with $S_{\rm base}$, for every new endpoint $y$ and existing finite set $E$, exclude:
\begin{enumerate}
\item $y\in E$;
\item $y=x\pm d$ with $x\in E$ and $d$ an existing nonzero difference of members of $E$;
\item $y=(x+z)/2$ with $x,z\in E$.
\end{enumerate}
Choose the two endpoints in disjoint ordered subintervals of each placement interval, avoiding these finitely many points. New differences cannot equal old differences by the second exclusion. Among new ordered differences, equality with the same orientation forces the same old endpoint; equality across orientations would make $y$ a forbidden midpoint. Thus every nonzero ordered difference involving a new endpoint is unique in the completed set, even if old--old differences repeat. The set $S_0$ of all endpoints and base breakpoints is closed; its only possible accumulation points are $a,b$, already included. For every fixed $\delta\ne0$, only finitely many markers $t$ can have $t+\delta\in S_0$ (indeed at most one if $t$ is an added endpoint).

On $(l_n,r_n)$ add the positive bump
\[
 \varepsilon_n\exp\{-1/[(x-l_n)(r_n-x)]\},
\]
extended by zero. Choose $\varepsilon_n>0$ so its derivative sup norms through order $n$ are at most $2^{-n}d_n^n$, where $d_n=\min(1,l_n-a,b-r_n)>0$. The sum and each fixed derivative converge uniformly by this bound (apart from a finite prefix), so the smooth sum vanishes flat at $a,b$; on the interior the sum is locally finite. Its new endpoints are genuine nonanalytic markers: the bump is flat but nonzero on one side, the remaining base is analytic nearby and no other bump occurs there. Off $S_0$ the profile is analytic. Positivity throughout $I^\circ$ and the two unequal plateaus are retained. Normalize by its positive affine mass. This constructs $h_0$ independently of all eventual menus.

\section{Joint gradient independence}
All variations below are real $C_c^\infty(I^\circ)$. Suppose a real linear combination of the moment, affine norm, reduced observed and target differentials annihilates every such variation. By continuity of the gradients and the fundamental lemma this is a pointwise relation on the entire connected interior.

\subsection{Model A: short translated gradients and their confluent jets}
For Theorem~\ref{main} take the ordinary short-tag values, already deduplicated. For Theorem~\ref{uniform}, use a multiset of $m$ squared nodes, padded when needed. Write $\mu_0$ for the multiplicity at zero and $\mu_i$ for those at distinct positive centers $s_i=\eta_i^2$. Let $q$ count all nodes with $\eta<\ell$, including zero. Impose $G_F,G_R$ jets of orders $0,\ldots,\mu_0$ at zero (the anchors $F_0,V$ counted once) and orders $0,\ldots,\mu_i-1$ at every positive center, including width and long centers. For $G_I$ impose orders $0,\ldots,\mu_0-1$ at zero and $0,\ldots,\mu_i-1$ at strictly short positive centers only. Include the other calibrations and target. The three spectral families have $m+1,m+1,q$ rows, and the total dimension is $2(m+1)+q+\#\mathcal J+2$. Imaginary rows at width/long centers are identically zero; the nearby shorter menus will be handled by Lemma~\ref{guard}, not by simply discarding their raw data. At every positive center convert its jets to ordinary $\eta$ derivatives by the invertible triangular transformation above. Fix a distinct center $0<\eta<\ell$. Take added endpoints $t\to a$ so $x_*=t+\eta\in I^\circ$. For each of the finitely many other shifts $\tau$ in $\{0,\pm\eta_i\}$ with $\tau\ne-\eta$, the condition $x_*+\tau\in S_0$ would force $t+\delta\in S_0$ for fixed $\delta=\eta+\tau\ne0$. Only finitely many candidate markers are thereby excluded. Choose a remaining one. Closedness of $S_0$ ensures neighborhoods where all other shifted arguments are analytic for $h_0$ and its derivative; Lemma~\ref{robin}(1) gives analyticity of their $\mathcal Lh_0$ as well. The unshifted affine norm and all zero principal jets are analytic there since $\tau=0$ was included. The moment, reflected, target and thermal-remainder terms are all analytic there. The only possibly nonanalytic terms in the relation are
\[
 \sum_j\{c_j(\mathcal L h_0)^{(j)}(x-\eta)+d_j h_0^{(j+1)}(x-\eta)\}.
\]
At each order the two coefficients are the actual $R_\eta,I_\eta$ jet coefficients multiplied by $\pi c_\perp(-1)^j$, by \eqref{jetR}--\eqref{jetI}. The relation makes this sum analytic near $x_*$; Lemma~\ref{robin}(2) contradicts the marker at $t$ if any coefficient is nonzero. Thus both jet blocks vanish in their entirety. Repeat for every distinct short tag. This requires neither a minimum separation nor a bound on differences of individual derivative orders; selecting a different marker for each center never changes the pre-menu baseline.

\subsection{Model A: unshifted calibrated jets and long shifts}
All remaining positive directional centers satisfy $\eta\ge\ell$. In the pointwise theorem only their ordinary real values are retained; in the uniform theorem all indicated real jet orders remain. Their imaginary records are identically zero at those centers. For $x\in I^\circ$, both $x\pm\eta$ lie strictly outside $I$, including at $\eta=\ell$. Thus the shifted $\mathcal Lh_0$ functions are analytic on the connected interior by Lemma~\ref{robin}(1).

After eliminating positive short-tag directional blocks, the unshifted nonanalytic relation has exactly the form in Lemma~\ref{robin}(3). The derivative coefficients multiply $(\mathcal Lh_0)^{(2j)}$ for $0\le j\le\mu_0$ (includes true $V$), and $h_0^{(2j+2)}$ for $0\le j<\mu_0$, by \eqref{zeroR}--\eqref{zeroI}; for the pointwise theorem simply retain $V$. The zeroth coefficient is a real constant times $e^x$ from $Q$. All other terms are analytic. Any nonzero derivative coefficient would force analyticity of $h_0$ at an interior marker, a contradiction. If the derivative coefficients vanish, a nonzero $Q$ coefficient similarly forces analyticity by division by $e^x$. This proves full unshifted rank, even for the all-zero multiset $\mu_0=m$. In the reflected-only pointwise A case an arbitrary plateau baseline also suffices: the same regularity on the entire connected interior contradicts its two unequal constant plateaus.

For the long real directional tags it remains to eliminate the translated nonlocal coefficients; analyticity on the support interior alone would not suffice. Define
\[
 C_f(z)=\pi^{-1}\int_I\frac{h_0(t)}{z-t}\,dt ,\qquad z\notin I .
\]
At real $x\notin I$, $\mathcal Lh_0(x)=C_f'(x)=-\pi^{-1}\int_I h_0(t)/(x-t)^2dt$: the formula is the negative inward normal derivative of the Poisson extension $P_y*h_0$, $P_y(x)=y/[\pi(x^2+y^2)]$. Differentiation at $y=0$ off support is justified by positive distance and dominated convergence, and the Fourier multiplier $e^{-y|\nu|}$ gives the same derivative $-\mathcal Lh_0$. The residual relation on $I^\circ$ now reads
\begin{equation}\label{longrelation}
  A_0(x)+\sum_{\eta\ge\ell}\sum_j c_{\eta j}
 [C_f^{(j+1)}(x+\eta)+(-1)^j C_f^{(j+1)}(x-\eta)]=0 .
\end{equation}
Here the sum is finite and $A_0$ is holomorphic in a common strip $|\operatorname{Im}z|<a'<\pi$, including the moments, thermal remainder jets and reflected/band gradients. The sign $(-1)^j$ follows from the ordinary tag derivatives in \eqref{jetR}; for the pointwise result only $j=0$ occurs. The shifted closed cuts $I\pm\eta$ may overlap, but none intersects $I^\circ$. The strip minus their union is connected: both open half-strips are connected through $I^\circ$, and any other real point in the domain connects to a half-strip. Hence \eqref{longrelation} extends by the identity theorem there.

For $y>0$ the upper/lower difference is
\[
 C_f(x+iy)-C_f(x-iy)=-2i(P_y*h_0)(x).
\]
Differentiating $j+1$ times in $x$ gives $-2i(P_y*h_0^{(j+1)})(x)$, using integration by parts with smooth compact support. As $y\downarrow0$, the approximate identity converges uniformly to $h_0^{(j+1)}$ (bounded and uniformly continuous). The analytic $A_0$ term has zero jump. The upper/lower difference of \eqref{longrelation} therefore yields on all of $\mathbb R$
\begin{equation}\label{jump}
  \sum_{\eta\ge\ell}\sum_j c_{\eta j}
 [h_0^{(j+1)}(x+\eta)+(-1)^j h_0^{(j+1)}(x-\eta)]=0 .
\end{equation}
If any coefficient is nonzero, select the largest shift $\eta_*$ with a nonzero jet coefficient. The far-left endpoint $a-\eta_*$ of the translated support is strictly before all other remaining supports. On a small open interval immediately to its right only $\sum_j c_{\eta_* j}h_0^{(j+1)}(x+\eta_*)$ can survive. Hence, if any coefficient there is nonzero, $h_0$ solves a homogeneous constant-coefficient ODE of positive finite order on an interval immediately right of $a$. Its smooth zero extension has all required initial derivatives zero at $a$. Linear IVP uniqueness forces it to vanish on that interval, contradicting positive interior support. Thus all coefficients at $\eta_*$ vanish. Peel the remaining shifts in descending order. The $j=0$ argument is the ordinary-value case. This proves all long and width real jet coefficients vanish irrespective of overlapping cuts, touching endpoints, or arbitrarily close distinct shifts.

The remaining A relation consists only of moment terms plus an analytic spectral gradient $g_b$ with $b$ a combination of reflected cosine values (or their finite Hermite jets, including $F_0$) plus the target multiplier. It vanishes throughout $I^\circ$ and hence on any plateau.

\subsection{Common final spectral test and model B}
In model B, with the independent finite basis chosen above (including needed filtered denominators), there are no raw or nonlocal terms to remove. Its annihilator is a combination of moments, the affine norm and an analytic spectral gradient. In A the affine norm coefficient is already zero. In either situation, writing $b=\sum_l\beta_l b_l+\kappa b_J$, the relation on both plateaus is
\begin{equation}\label{ann}
 \sum_{j\in\mathcal J}\alpha_j e^{(j+1)x}+\gamma e^x h_0(x)+g_b(x)=0 ,
\end{equation}
where $\gamma=0$ in A, and in the confluent A case the spectral basis consists, up to the invertible positive-center jet changes, of the zero-center even monomials $1,\nu^2,\ldots,\nu^{2\mu_0}$ and $\partial_\eta^j\cos(\eta\nu)$ at the distinct positive centers and indicated orders. On the first plateau $h_0=A_1$, the operator
\[
 \mathcal P(\partial_x)=\prod_{j\in\mathcal J}(\partial_x-j-1)
\]
annihilates all affine calibration terms there because $0\in\mathcal J$. Thus $\mathcal P(\partial_x)g_b=0$ on an open interval, hence on the real axis by analytic uniqueness. Fourier uniqueness applied to \eqref{grad} yields
\[
 \mathcal P(i\nu)W(\nu)b(\nu)\overline{H_0(\nu)}=0\quad\text{a.e.}
\]
The polynomial has no real-frequency zero; $W>0$ a.e. and $H_0$ is nonzero entire, its real zeros isolated. Thus $b=0$ a.e. In A the reflected cosine jets, together with the zero-frequency polynomial (a constant for a pointwise zero tag), form an exponential polynomial in $\nu$:
\[
 \partial_\eta^j\cos(\eta\nu)
 =\tfrac12\big[(i\nu)^j e^{i\eta\nu}+(-i\nu)^j e^{-i\eta\nu}\big].
\]
Off the target band this exponential polynomial vanishes a.e., hence identically. Distinct signed frequencies (including frequency zero for the zero-center polynomial) are independent over polynomials. To see this, isolate a frequency $\lambda$ by applying the product over the other frequencies $\lambda'$ of $(\partial_\nu-i\lambda')^{1+d}$, where $d$ is the maximum polynomial degree. This kills all other terms. On the surviving polynomial factor, each operator $\partial_\nu+i(\lambda-\lambda')$ is invertible on the finite degree space (triangular with nonzero diagonal). Thus the surviving polynomial is zero. Repeating at each signed frequency and inspecting powers of $\nu$ forces every reflected jet coefficient to vanish. The zero-center coefficients vanish likewise by independence of their distinct even powers, and the target coefficient then vanishes since $J$ is nonempty. In B the target jump \eqref{targetmult} is outside the chosen independent measured span, so all spectral coefficients vanish there as well.

On the first plateau the remaining distinct exponentials give $\alpha_j=0$ for $j\ne0$ and $\alpha_0+\gamma A_1=0$. The second gives $\alpha_0+\gamma A_2=0$. The unequal heights force $\gamma=\alpha_0=0$. This last argument includes the original B theorem for any plateau baseline; A also permits every plateau baseline for its reflected-only and raw-zero-tag subcase. Full finite joint differential rank is proved with legal real supported variations after removing only exact dependencies, including every reduced Hermite limit required by Theorem~\ref{uniform}.
\section{A shared exact supported correction}\label{sec:correction}
Given onto joint derivative at a fixed observation map, the gradient evaluation vectors on $I^\circ$ span the finite coordinate space. Choose distinct points with independent vectors and narrow disjoint real smooth unit-integral bumps about them. Their integrated gradient matrix is invertible by continuity; its inverse gives smooth compact directions $v_j$ with identity derivative. Equivalently choose any finite right inverse on the coordinate space. All true observations and target are quadratic on the affine family, and moments linear. Thus the exact joint difference in coordinates $u$ is $u+R(u)$ with $R$ homogeneous quadratic. There is $C\ge1$ such that
\begin{equation}\label{quadratic}
 \|R(u)\|\le C\|u\|^2,\qquad
 \|R(u)-R(v)\|\le C(\|u\|+\|v\|)\|u-v\|.
\end{equation}
Suppose the correction is supported in a compact $K_0\subset I^\circ$, $p_*=\min_{K_0}h_0>0$, and its $C^0$ and $C^k$ norms are bounded by $2B_0\|u\|$ and $2B_k\|u\|$ with $B_0\ge1$. Such constants exist for the chosen finite family, also after smooth affine-coordinate change. For any desired tolerance $r>0$ choose
\begin{equation}\label{radius}
 c=\min\left\{\frac1{16C},\frac{p_*}{16B_0},
                   \frac{r}{16\max(1,B_k)}\right\}>0.
\end{equation}
On $\|u\|\le2c$, the map $u\mapsto ce_T-R(u)$ (where $e_T$ is the unit target coordinate) has norm at most $5c/4$ and Lipschitz constant $\le1/4$, by \eqref{quadratic}. Its fixed point solves the exact joint difference $ce_T$. Every calibration and observation remains unchanged, including redundant rows, and the target increases by $c$. The correction is at most $4B_0c\le p_*/4$ on $K_0$ and zero elsewhere; positivity, smoothness, full support and reflection are preserved. Its $C^k$ norm is at most $4B_kc\le r/4<r$. This proves the pointwise assertion. For every deterministic finite transcript on the pre-menu baseline, freeze the realized queries including necessary denominators and solve the corresponding fixed map. Induction matches replies, subsequent decisions and stopping; distinct targets share identical outputs. Theorem~\ref{main} follows. Its correction radius can still depend on the menu.

\section{Uniform finite-budget correction through collisions}
The preceding pointwise construction alone does not control its radius as tags merge or cross the support width. We now prove Theorem~\ref{uniform} using actual confluent nonlinear observations, not raw duplicate rows.

\subsection{A continuous normalized observation map}
Use the compact ordered multiset space of squared tags
\[
 \mathcal S_m=\{0\le t_1\le\cdots\le t_m\le S\}.
\]
Pad a shorter list by repeating a legal squared tag (or zero if none are listed). For $G=G_F,G_R$, retain $G(0)$ once and append the prefix coordinates $[0,t_1,\ldots,t_j]G(h)$ for $1\le j\le m$. At a fixed limiting multiset $t^0$, let $q=\#\{i:\sqrt{t_i^0}<\ell\}$. For $G_I$ append $[t_1,\ldots,t_j]G_I(h)$ for $1\le j\le q$ only (empty for $q=0$). Keep this prefix length fixed in the chart about $t^0$. The Hermite--Genocchi formula at any $n+1$ nodes is
\[
 [z_0,\ldots,z_n]G(h)=\frac{1}{n!}\mathbb E_\theta
 \left[G^{(n)}\left(\textstyle\sum_{i=0}^{n}\theta_i z_i\right)(h)\right].
\]
Here $G^{(n)}$ denotes the $n$th squared-tag derivative and $\theta$ is uniform on the simplex of nonnegative weights summing to one. This formula follows from the recursive divided difference and repeated integration. An elementary verification uses the monomial $s^p$: its divided difference at $n+1$ nodes is zero for $p<n$ and otherwise the complete homogeneous polynomial of degree $p-n$ in the nodes (by the recursion). The simplex moment $\mathbb E\theta^\alpha=n!\prod_i\alpha_i!/(n+\sum_i\alpha_i)!$, from repeated beta integrals, gives exactly that polynomial by multinomial expansion. Approximate an arbitrary $C^n$ function in $C^n$ by uniformly approximating its $n$th derivative by polynomials and integrating with the same lower initial jets. The formula follows at distinct knots and is continuous on repetitions, where complete collision gives the usual derivative divided by $n!$. The argument applies to the true tag functions on every finite family of smooth compact variations.

At a fixed sorted list $(z_0,\ldots,z_n)$, including the anchor for F/R, the Newton polynomial uses basis $\pi_j(s)=\prod_{i<j}(s-z_i)$ ($\pi_0=1$) and the successive prefix coefficients. It matches Hermite data including repeated centers: for polynomial tag functions it is the remainder upon division by the monic nodal polynomial, true at distinct knots and continuous under collisions; $C^{m-1}$ polynomial approximation gives the assertion for the smooth squared-tag functions (use $C^m$ for the anchored lists). Conversely the map from Newton coefficients to those Hermite values is triangular: row $j$ evaluates the derivative of order $p_j=\#\{i<j:z_i=z_j\}$ at $z_j$. Later columns vanish to order $>p_j$, and the diagonal entry is
\[
 p_j!\!\prod_{i<j,\,z_i\ne z_j}(z_j-z_i)\ne0 .
\]
Hence exact agreement of prefix coordinates is equivalent to exact Hermite agreement at that multiset. This equivalence is only algebraic; no inverse of a matrix with small node gaps is used to obtain uniform estimates.

The chart map $\Phi_t^{q}$ consists of these true divided differences, the calibrations $M_j,Q$ (with $V,F_0$ already retained as anchors), and target $T$. At its center $t^0$ the derivative at $h_0$ is onto by the reduced Hermite-jet proof and the invertible within-family Newton change of rows. We make no such rank claim for the full imaginary list at width.

\subsection{Compact charts and an actual uniform nonlinear solve}
At any $t^0\in\mathcal S_m$ choose finitely many real smooth compact interior directions $v_j$ giving the identity joint derivative at $t^0$. On their finite affine family the actual coordinate difference is
\[
 \Phi_t^{q}(h_0+\textstyle\sum_j u_jv_j)-\Phi_t^{q}(h_0)=A_tu+Q_t(u),
\]
with $Q_t$ homogeneous quadratic: all nonlinear raw records and $T$ are exactly quadratic before taking divided differences; moments are linear. The prefix operation acts linearly on the whole tag function. For these fixed directions all linear and quadratic coefficients are continuous in $t$ on $\mathcal S_m$: their Fourier expressions have Schwartz transforms times the true at-most-linear directional weight and the finite polynomial bounds of the parity-normalized derivatives through order $m$ above; thermal weights decay exponentially. Integrable majorants for the finite family and the simplex formula justify continuity even when nodes coincide. This gives bounded coefficients on the compact multiset space, not bounds that deteriorate with small spacings.

Because $A_{t^0}=I$, take a relative open neighborhood where $\|A_t-I\|<1/2$ and hence $\|A_t^{-1}\|\le2$. Let $K$ be the union of these finitely many direction supports and $\delta=\operatorname{dist}(K,\{a,b\})>0$. These directions were selected using all interior variations, before restricting to a seam neighborhood. Shrink this same neighborhood so that the first $q$ moving knots remain strictly short and every omitted index $j>q$ has $\sqrt{t_j}>\ell-\delta/2$. This is possible by continuity even if all omitted centers equal width, or $M=\ell$ (relative neighborhoods suffice); if a list is empty its condition is vacuous. Lemma~\ref{guard} guarantees exact matching of all omitted actual imaginary rows for every correction in this chart, even if omitted knots move below width. No linear approximation of that equality is used.

The resulting neighborhoods cover $\mathcal S_m$. A finite subcover provides finitely many such lists of directions; their dimensions may differ, since $q$ varies across centers. Each chart has its own target coordinate and inverse, with no need for a global continuous selection. Their common support union $K_0$ is compact in $I^\circ$, so $p_*=\min_{K_0}h_0>0$. Let $B_0\ge1$ and $B_k$ bound the linear direction-map norms in $C^0$ and $C^k$ across those lists (also in affine coordinate if desired). In each selected chart use adjusted coefficients $A_t^{-1}u$. The exact joint difference becomes $u+R_t(u)$ with
\[
 \|R_t(u)\|\le C\|u\|^2,\qquad
 \|R_t(u)-R_t(v)\|\le C(\|u\|+\|v\|)\|u-v\|.
\]
Here a single $C\ge1$ exists by continuity, compactness, the finite cover and the bound $2$ on each adjusted inverse. This is uniform control on the genuinely nonlinear maps, not an inference of uniformity from pointwise IFT radii.

Use the shared correction of Section~\ref{sec:correction}, with these now uniform constants $C,p_*,B_0,B_k$ in \eqref{radius}. In every chart its fixed point solves the exact joint difference $ce_T$. All calibrations and retained Newton coordinates are preserved; all F/R records and retained normalized imaginary records match, and all omitted imaginary records match exactly by the chart support guard. The same positive support and tolerance bounds hold in all charts. The constant $c>0$ therefore does not depend on the list of tags, including arbitrary collisions at zero and from both sides of the width seam.

For any deterministic adaptive strategy with at most $m$ admissible absolute tags on $h_0$, freeze its actual transcript, adjoin the positive normalization denominators and sort/pad its tags. The same construction matches every queried value (including zero, where $I_0$ is identically zero, and positive tags by undoing normalization), whether a signed reflected or directional quadrature or a permitted normalized record; induction matches every next choice and stopping/output. The two outputs must coincide but their targets differ by $c$, so the absolute target error is at least $c/2$ in one world (or $c/[2F_0(h_0)]$ for the target normalized by $F_0$). This proves Theorem~\ref{uniform}. The compact cover uses the reduced rank at each center and exact support guard on its moving neighborhood; neither a small-gap inverse of raw records nor a full imaginary matrix at width is assumed.

\section{Scope and reproducibility}
The uncertainty is a variable compact affine waveform under finitely calibrated features, not a fixed known waveform or complete directional spectrum. Neither model describes full interacting gravity, clock or area projection, physical gluing, or fixed-source pure extensions. Model A is unfiltered and includes the raw variance; B uses the separately stipulated Gaussian aperture without that extra raw calibration. Uniform separation concerns fixed finite $m,M$ on $[0,M]$, including zero, width and long tags. No growth rate, uniform unbounded-tag result, noise or randomized-query guarantee is asserted. Twelve exact source-archive diagnostics check the gradient and interpolation algebra, support guard and long-shift jumps; the general theorems follow from the analytic proofs.
\enlargethispage{\baselineskip}
{\small\noindent\textbf{Use of AI and contact.} ChatGPT extensively assisted mathematical research, proof development, drafting and checking under the author's direction. \texttt{lintao\_mailbox@163.com}; ORCID 0009-0004-1291-515X.\par}

\end{document}